\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Disproof of def\_c(G) <= |V(G)| for cyclic deficiency},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15},
  pdfkeywords={edge colouring, cyclic interval colouring, cyclic deficiency, counterexample, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\defc}{\mathrm{def}_c}
\newcommand{\dfi}{\mathrm{def}}
\newcommand{\lean}[1]{\path{#1}}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{acp8}{6514}{%
  \ifstrequal{#1}{acp_m8}{45}{%
  \ifstrequal{#1}{all_claims}{20}{%
  \ifstrequal{#1}{arc_sets}{510}{%
  \ifstrequal{#1}{arc_t_max}{8}{%
  \ifstrequal{#1}{block_improper}{272}{%
  \ifstrequal{#1}{colour_pairs}{635}{%
  \ifstrequal{#1}{colour_repeats}{16}{%
  \ifstrequal{#1}{colour_runs}{651}{%
  \ifstrequal{#1}{compared_claims}{20}{%
  \ifstrequal{#1}{cuts_replayed}{43{,}890}{%
  \ifstrequal{#1}{edges8}{16{,}401}{%
  \ifstrequal{#1}{gap8}{2}{%
  \ifstrequal{#1}{graph_h_max}{8}{%
  \ifstrequal{#1}{h4_witness_cost}{108}{%
  \ifstrequal{#1}{h_brute}{3}{%
  \ifstrequal{#1}{h_double}{11}{%
  \ifstrequal{#1}{h_scan}{60}{%
  \ifstrequal{#1}{h_star}{8}{%
  \ifstrequal{#1}{internal8}{3280}{%
  \ifstrequal{#1}{lb6}{367}{%
  \ifstrequal{#1}{lb7}{2190}{%
  \ifstrequal{#1}{lb8}{9844}{%
  \ifstrequal{#1}{lean_claims}{20}{%
  \ifstrequal{#1}{leaves8}{6561}{%
  \ifstrequal{#1}{main_claims}{6}{%
  \ifstrequal{#1}{main_lean}{6}{%
  \ifstrequal{#1}{mid_h_max}{9}{%
  \ifstrequal{#1}{nv4}{122}{%
  \ifstrequal{#1}{nv5}{365}{%
  \ifstrequal{#1}{nv6}{1094}{%
  \ifstrequal{#1}{nv7}{3281}{%
  \ifstrequal{#1}{nv8}{9842}{%
  \ifstrequal{#1}{ov_h_max}{11}{%
  \ifstrequal{#1}{ov_u11}{794{,}704}{%
  \ifstrequal{#1}{ov_u2}{1}{%
  \ifstrequal{#1}{ov_u3}{16}{%
  \ifstrequal{#1}{ov_u4}{81}{%
  \ifstrequal{#1}{ov_u5}{364}{%
  \ifstrequal{#1}{ov_u6}{1449}{%
  \ifstrequal{#1}{ov_u7}{5440}{%
  \ifstrequal{#1}{ov_u8}{19{,}593}{%
  \ifstrequal{#1}{rand_h_max}{4}{%
  \ifstrequal{#1}{random_failed}{17}{%
  \ifstrequal{#1}{tern_h_max}{8}{%
  \ifstrequal{#1}{twice_lb8}{19{,}688}{%
  \ifstrequal{#1}{ub2}{4}{%
  \ifstrequal{#1}{ub3}{25}{%
  \ifstrequal{#1}{ub8}{27{,}340}{%
  \ifstrequal{#1}{ub9}{95{,}137}{%
  \ifstrequal{#1}{written_claims}{0}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{acp8}{six thousand five hundred fourteen}{%
  \ifstrequal{#1}{acp_m8}{forty-five}{%
  \ifstrequal{#1}{all_claims}{twenty}{%
  \ifstrequal{#1}{arc_sets}{five hundred ten}{%
  \ifstrequal{#1}{arc_t_max}{eight}{%
  \ifstrequal{#1}{block_improper}{two hundred seventy-two}{%
  \ifstrequal{#1}{colour_pairs}{six hundred thirty-five}{%
  \ifstrequal{#1}{colour_repeats}{sixteen}{%
  \ifstrequal{#1}{colour_runs}{six hundred fifty-one}{%
  \ifstrequal{#1}{compared_claims}{twenty}{%
  \ifstrequal{#1}{cuts_replayed}{forty-three thousand eight hundred ninety}{%
  \ifstrequal{#1}{edges8}{sixteen thousand four hundred one}{%
  \ifstrequal{#1}{gap8}{two}{%
  \ifstrequal{#1}{graph_h_max}{eight}{%
  \ifstrequal{#1}{h4_witness_cost}{one hundred eight}{%
  \ifstrequal{#1}{h_brute}{three}{%
  \ifstrequal{#1}{h_double}{eleven}{%
  \ifstrequal{#1}{h_scan}{sixty}{%
  \ifstrequal{#1}{h_star}{eight}{%
  \ifstrequal{#1}{internal8}{three thousand two hundred eighty}{%
  \ifstrequal{#1}{lb6}{three hundred sixty-seven}{%
  \ifstrequal{#1}{lb7}{two thousand one hundred ninety}{%
  \ifstrequal{#1}{lb8}{nine thousand eight hundred forty-four}{%
  \ifstrequal{#1}{lean_claims}{twenty}{%
  \ifstrequal{#1}{leaves8}{six thousand five hundred sixty-one}{%
  \ifstrequal{#1}{main_claims}{six}{%
  \ifstrequal{#1}{main_lean}{six}{%
  \ifstrequal{#1}{mid_h_max}{nine}{%
  \ifstrequal{#1}{nv4}{one hundred twenty-two}{%
  \ifstrequal{#1}{nv5}{three hundred sixty-five}{%
  \ifstrequal{#1}{nv6}{one thousand ninety-four}{%
  \ifstrequal{#1}{nv7}{three thousand two hundred eighty-one}{%
  \ifstrequal{#1}{nv8}{nine thousand eight hundred forty-two}{%
  \ifstrequal{#1}{ov_h_max}{eleven}{%
  \ifstrequal{#1}{ov_u11}{seven hundred ninety-four thousand seven hundred four}{%
  \ifstrequal{#1}{ov_u2}{one}{%
  \ifstrequal{#1}{ov_u3}{sixteen}{%
  \ifstrequal{#1}{ov_u4}{eighty-one}{%
  \ifstrequal{#1}{ov_u5}{three hundred sixty-four}{%
  \ifstrequal{#1}{ov_u6}{one thousand four hundred forty-nine}{%
  \ifstrequal{#1}{ov_u7}{five thousand four hundred forty}{%
  \ifstrequal{#1}{ov_u8}{nineteen thousand five hundred ninety-three}{%
  \ifstrequal{#1}{rand_h_max}{four}{%
  \ifstrequal{#1}{random_failed}{seventeen}{%
  \ifstrequal{#1}{tern_h_max}{eight}{%
  \ifstrequal{#1}{twice_lb8}{nineteen thousand six hundred eighty-eight}{%
  \ifstrequal{#1}{ub2}{four}{%
  \ifstrequal{#1}{ub3}{twenty-five}{%
  \ifstrequal{#1}{ub8}{twenty-seven thousand three hundred forty}{%
  \ifstrequal{#1}{ub9}{ninety-five thousand one hundred thirty-seven}{%
  \ifstrequal{#1}{written_claims}{zero}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{bound_rows}{%
5 & 365 & 3 & 364 & 0.002 & 0.300 \\
6 & 1{,}094 & 367 & 1{,}449 & 0.083 & 0.332 \\
7 & 3{,}281 & 2{,}190 & 5{,}440 & 0.143 & 0.356 \\
8 & 9{,}842 & 9{,}844 & 19{,}593 & 0.187 & 0.374 \\
9 & 29{,}525 & 39{,}369 & 68{,}620 & 0.222 & 0.388 \\
10 & 88{,}574 & 147{,}625 & 235{,}377 & 0.250 & 0.399 \\
11 & 265{,}721 & 531{,}444 & 794{,}704 & 0.272 & 0.408 \\
12 & 797{,}162 & 1{,}860{,}046 & 2{,}649{,}825 & 0.291 & 0.416 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Disproof of $\mathrm{def}_{c}(G) \le |V(G)|$...]{Disproof of $\mathrm{def}_{c}(G) \le |V(G)|$ for cyclic deficiency}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1711-04292-cyclic-deficiency-graphs}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Asratian, Casselgren and Petrosyan conjectured that every graph $G$ satisfies $\mathrm{def}_c(G)\le|V(G)|$ (arXiv:1711.04292v1, Conjecture 5.4). Here $\mathrm{def}_c(G)$ is the least total number of colours added at the vertices of a proper edge colouring to make every colour set a cyclic interval. We disprove this conjecture and determine the exact leading constant of our counterexample family. Let $G_h$ be the complete ternary tree of height $h$ plus one apex joined to its $3^h$ leaves. Cutting the colour cycle at two apex colours, applying a signed ternary weight bound, and double counting yields $2\,\mathrm{def}_c(G_h)\ge(h-5)\,3^h+5$ for all $h\ge 1$; hence $\mathrm{def}_c(G_h)>|V(G_h)|$ and the ordinary interval deficiency satisfies $\mathrm{def}(G_h)>|V(G_h)|$ for all $h\ge 8$, with $\mathrm{def}_c(G_8)\ge 9844>9842=|V(G_8)|$. Conversely, an explicit overlapping-range colouring proves $72\,\mathrm{def}_c(G_h)\le(36h-73)\,3^h+144-63(-1)^h$ for all $h\ge 2$ and $2\,\mathrm{def}_c(G_h)\le h\,3^h$ for all $h\ge 1$, giving $\lim_{h\to\infty}\mathrm{def}_c(G_h)/(h\,3^h)=1/2$ and $\mathrm{def}_c(G_h)\le|V(G_h)|$ for $1\le h\le 5$. Pure-kernel Lean 4 checks all 20 of 20 tracked results, including all 6 of 6 main results. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1711-04292-cyclic-deficiency-graphs}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A proper edge colouring of a finite simple graph $G$ is an \emph{interval colouring} if the colours at every vertex form consecutive integers~\cite{asratiankamalian1994}. Giaro, Kubale and Ma\l{}afiejski~\cite{gkm1999,gkm2001} measured failure of interval colourability by the \emph{deficiency} $\dfi(G)$, the least number of pendant edges whose attachment yields an interval colourable graph. Motivated by cylindrical open-shop scheduling, de Werra and Solot~\cite{dewerrasolot1991} introduced \emph{cyclic interval colourings}, where at every vertex the incident colour set or its complement in $\{1,\dots,t\}$ is an interval. Asratian, Casselgren and Petrosyan~\cite{acp2019} then defined the \emph{cyclic deficiency} $\defc(G)$ (Definition~\ref{def:defc}) as the least total number of colours added at the vertices of a proper edge colouring to make every colour set a cyclic interval.

Knowing no graph with $\defc(G)>|V(G)|$, Asratian, Casselgren and Petrosyan stated the following conjecture~\cite[Conjecture~5.4]{acp2019}.

\begin{quote}
\textbf{Conjecture of Asratian, Casselgren and Petrosyan.} \emph{For every graph $G$, $\defc(G)\le|V(G)|$.}
\end{quote}

They verified this bound for graphs of maximum degree at most five, bipartite graphs of maximum degree at most eight, and graphs with $\Delta-\delta\le 2$~\cite{acp2019}. We refute the conjecture already for bipartite graphs and determine the exact leading constant of our family. For $h\ge 1$, let $T_h$ be the complete ternary tree of height $h$ with $3^h$ leaves at depth $h$, and let $G_h$ be $T_h$ plus an \emph{apex} joined to every leaf (Definition~\ref{def:gh}), so $|V(G_h)|=(3^{h+1}+1)/2$.

\begin{highlightbox}
\begin{theorem}[Lower bound for the cyclic deficiency of $G_h$]\label{thm:bound}
For every $h\ge 1$ and every natural number $d$ with $\defc(G_h)\le d$,
\[
  h\,3^h+5\;\le\;2d+5\cdot 3^h .
\]
Equivalently, $2\,\defc(G_h)\ge(h-5)\,3^h+5$.
\end{theorem}

\begin{corollary}[An infinite family of counterexamples]\label{cor:family}
For every $h\ge\val{h_star}$, $\defc(G_h)>|V(G_h)|$.
\end{corollary}

\begin{corollary}[Disproof of the conjecture]\label{cor:disproof}
Conjecture~5.4 of Asratian, Casselgren and Petrosyan~\cite{acp2019} is false: some finite simple graph $G$ satisfies $\defc(G)>|V(G)|$.
\end{corollary}

\begin{theorem}[Midpoint-shift upper bound]\label{thm:upper}
For every $h\ge 2$,
\[
  2\,\defc(G_h)\;\le\;(4h-7)\,3^{h-1}+5 .
\]
\end{theorem}

\begin{theorem}[Overlapping-range upper bound]\label{thm:exact-upper}
For every $h\ge 2$, there exists a natural number $d$ with $\defc(G_h)\le d$ and, over $\ZZ$,
\[
  72d\;\le\;(36h-73)\,3^h+144-63(-1)^h .
\]
Equivalently, $72\,\defc(G_h)\le(36h-73)\,3^h+144-63(-1)^h$.
\end{theorem}

\begin{corollary}[Exact asymptotic limit]\label{cor:limit}
We have
\[
  \lim_{h\to\infty}\frac{\defc(G_h)}{h\,3^h}\;=\;\frac{1}{2}.
\]
\end{corollary}
\end{highlightbox}

\begin{proposition}[Base case $h=1$]\label{prop:g1}
We have $\defc(G_1)=0$.
\end{proposition}

\begin{corollary}[Midpoint linear upper bound]\label{cor:upper-linear}
For every $h\ge 1$, $3\,\defc(G_h)\le 2h\,3^h$.
\end{corollary}

\begin{corollary}[Subtraction-free upper bound]\label{cor:exact-upper-nat}
For every $h\ge 2$, there exists $d\in\mathbb{N}$ with $\defc(G_h)\le d$ and $72d+73\cdot 3^h\le 36h\,3^h+c_h$, where $c_h=81$ if $h$ is even and $c_h=207$ if $h$ is odd.
\end{corollary}

\begin{corollary}[Tight linear upper bound]\label{cor:exact-linear}
For every $h\ge 1$, $2\,\defc(G_h)\le h\,3^h$.
\end{corollary}

\begin{corollary}[Order bound for small heights]\label{cor:le-five}
For every $h$ with $1\le h\le 5$, $\defc(G_h)\le |V(G_h)|$.
\end{corollary}

\begin{corollary}[Two-sided sandwich]\label{cor:sandwich}
For every $h\ge 2$,
\[\begin{aligned}
  36(h-5)\,3^h+180 &\;\le\; 72\,\defc(G_h) \\
                   &\;\le\; (36h-73)\,3^h+144-63(-1)^h .
\end{aligned}\]
\end{corollary}

Writing $U_h=\bigl((36h-73)\,3^h+144-63(-1)^h\bigr)/72$ for $h\ge 2$ and $U_1=0$, Theorem~\ref{thm:exact-upper} tightens the midpoint-shift upper constant from $2/3$ (Theorem~\ref{thm:upper}) to $1/2$, matching Theorem~\ref{thm:bound} and yielding $\defc(G_h)\sim\tfrac{1}{2}h\,3^h\sim\tfrac{1}{3}|V(G_h)|\log_3|V(G_h)|$ via Corollary~\ref{cor:limit}. At $h=\val{h_star}$, $|V(G_{\val{h_star}})|=\val{nv8}$ while $\val{lb8}\le\defc(G_{\val{h_star}})\le\val{ov_u8}$ (Corollary~\ref{cor:g8} and Theorem~\ref{thm:exact-upper}, tightening the midpoint-shift cap $\val{ub8}$). For $1\le h\le 5$, the overlapping-range costs are $0,\val{ov_u2},\val{ov_u3},\val{ov_u4},\val{ov_u5}$ against orders $5,14,41,\val{nv4},\val{nv5}$, proving Corollary~\ref{cor:le-five} (clearing $h=5$ by one). Since $\defc(G)\le\dfi(G)$ (Lemma~\ref{lem:def-le}), every $G_h$ with $h\ge\val{h_star}$ also satisfies $\dfi(G_h)>|V(G_h)|$ (Corollary~\ref{cor:interval}), and $\defc(G_h)/|V(G_h)|$ grows linearly in $h$ (Corollary~\ref{cor:ratio}).

\begin{remark}[What is not proved]\label{rem:scope}
Corollaries~\ref{cor:le-five} and~\ref{cor:family} settle $\defc(G_h)\le|V(G_h)|$ for all $h\ge 1$ except $h\in\{6,7\}$: Theorems~\ref{thm:bound} and~\ref{thm:exact-upper} give $\val{lb6}\le\defc(G_6)\le\val{ov_u6}$ (against $|V(G_6)|=\val{nv6}$) and $\val{lb7}\le\defc(G_7)\le\val{ov_u7}$ (against $|V(G_7)|=\val{nv7}$), which neither prove nor refute the order bound there. Corollary~\ref{cor:sandwich} determines $\defc(G_h)$ up to an additive gap of $(107/72)3^h+O(1)$, not its exact value or the limiting behaviour of the $3^h$ remainder. The graph $G_{\val{h_star}}$ is not a smallest counterexample to Conjecture~5.4 of~\cite{acp2019}, in vertices or in maximum degree: Wu~\cite{wu2026} gives one with $39$ vertices (Section~\ref{sec:prior}). Section~\ref{sec:trust-boundary} records the verification tier of each tracked statement; the audited module \texttt{Cyclic\penalty5000{}Deficiency.\allowbreak{}Verify} excludes the stubs in \texttt{Challenge.lean}.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture: (i) lower and upper bounds and the disproof, (ii) proof ingredients, and (iii) verification tiers from Section~\ref{sec:trust-boundary} alongside the audited Lean~4 declaration count.}
  \label{fig:architecture}
\end{figure}

The lower bound rests on three ideas. First, cut the colour cycle at two apex colours separating $(3^h-1)/2$ apex colours from the rest. Second, pushing side membership up the tree with weights $3^{h-\mathrm{level}}$ represents a number near $3^h/2$ as a signed ternary sum with digits in $\{-2,\dots,2\}$, forcing at least $h$ straddling vertices per cut. Third, double counting over all $3^h$ cuts bounds the total arc excess. For the upper bounds, colouring apex edges consecutively in $\ZZ_{3^h}$ and each non-root tree edge by its child subtree's leaf-block midpoint shifted by $(-1)^{\mathrm{depth}}$ gives zero excess at the apex, leaves, bottom internal vertices ($m=3$), and the $h=1$ root, while every higher internal block of size $m\ge 9$ (and the root for $h\ge 2$) spans $2m/3$ steps ($2m/3+1$ residues), yielding the constant $2/3$ (Theorem~\ref{thm:upper}). To close the gap for $h\ge 2$, the overlapping-range colouring lets each left child send a colour near its right endpoint up to its parent and each right child near its left endpoint: with $r_1=r_2=1$ and $r_k=3^{k-1}+1-r_{k-1}\sim 3^k/4$ for $k\ge 3$, internal vertices of height $k\ge 3$ have arc length $2r_k+1\sim\tfrac{1}{2}m$ instead of $\sim\tfrac{2}{3}m$ (with zero excess at the apex, leaves, and non-root vertices of heights $1$ and $2$), dropping the leading constant from $2/3$ to $1/2$ (Theorem~\ref{thm:exact-upper}).

\paragraph{Earlier work.}
The tree-plus-apex graphs $G_h$ follow Petrosyan and Khachatrian~\cite{pk2014}. Theorem~4.5 of~\cite{acp2019} gives $\defc(\tilde{T})\ge|F(T)|-M(T)-2$, which on $T_h$ is $3^h-6h+1$ ($\val{acp8}<\val{nv8}$ at $h=\val{h_star}$; Remark~\ref{rem:acp45}). Charging each cut to $h$ vertices instead of a single path overcomes that barrier. Lemma~\ref{lem:def-le} proves $\defc(G)\le\dfi(G)$ (stated in~\cite{acp2019}). Bouchard, Hertz and Desaulniers~\cite{bhd2009} conjectured $\dfi(G)\le|V(G)|$ as recalled in~\cite{cp2026} and listed as open in~\cite[Section~5]{pk2017}; Wu~\cite{wu2026} also states a disproof of it. We have not read~\cite{bhd2009} and therefore do not verify its exact wording.

\paragraph{An illustration.}
Below, \texttt{G(h)} builds $G_h$ with children $3v+1,3v+2,3v+3$ and apex last, \texttt{bound(h)} rounds Theorem~\ref{thm:bound} up, and \texttt{witness\_\allowbreak{}box()} prints the first height where the lower bound exceeds $|V(G_h)|$.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: the first height where the bound exceeds $|V(G_h)|$\ }},
  labelposition=topline
]
def G(h):  # ternary tree of height h, apex on leaves
    a, n = (3**h - 1) // 2, (3**(h + 1) - 1) // 2
    E = [(v, 3*v + j) for v in range(a) for j in (1, 2, 3)]
    return n + 1, E + [(w, n) for w in range(a, n)]
def bound(h):  # Theorem 1 lower bound, rounded up
    return -(-((h - 5) * 3**h + 5) // 2)
def witness_box():
    h = next(k for k in range(1, 99) if bound(k) > G(k)[0])
    print(h, G(h)[0], bound(h))
witness_box()
\end{Verbatim}
\end{paperbox}

\noindent Output: \texttt{\val{h_star} \val{nv8} \val{lb8}} (checked by \texttt{compute.py}). Sections~\ref{sec:setup}--\ref{sec:consequences} give the definitions, main proofs, and consequences; Sections~\ref{sec:computation}--\ref{sec:prior} cover computation, the trust boundary, and prior work.

\section{Definitions, Notation, and Setup}\label{sec:setup}

All graphs are finite and simple. For $t\ge 1$, a \emph{proper $t$-edge colouring} $\alpha\colon E(G)\to\{1,\dots,t\}$ assigns distinct colours to incident edges (unused colours are permitted); $S(v,\alpha)$ denotes the $\deg v$ colours incident to $v$. An \emph{interval} is a set of consecutive integers (including $\emptyset$, which matters only for isolated vertices).

\begin{definition}[Cyclic deficiency~\cite{acp2019}]\label{def:defc}
Let $t\ge 1$. A set $A\subseteq\{1,\dots,t\}$ is a \emph{cyclic interval modulo $t$} if $A$ or $\{1,\dots,t\}\setminus A$ is an interval. The \emph{deficiency modulo $t$} of $A$ is the least size of a set $B\subseteq\{1,\dots,t\}$ such that $A\cup B$ is a cyclic interval modulo $t$. For a proper $t$-edge colouring $\alpha$ of $G$, the cyclic deficiency $\defc(v,\alpha)$ at $v$ is the deficiency modulo $t$ of $S(v,\alpha)$, and $\defc(G,\alpha)=\sum_{v}\defc(v,\alpha)$. Finally, $\defc(G)$ is the minimum of $\defc(G,\alpha)$ over all $t\ge 1$ and all proper $t$-edge colourings $\alpha$ of $G$.
\end{definition}

Identifying $\{1,\dots,t\}$ with $\ZZ_t=\ZZ/t\ZZ$, an \emph{arc} of length $\ell$ ($0\le\ell\le t$) is $\{s,s+1,\dots,s+\ell-1\}\subseteq\ZZ_t$, which has $\ell$ distinct residues. Lean encodes $\defc(G)\le d$ via Lemma~\ref{lem:defc-equiv} (\texttt{Cyclic\penalty5000{}Deficiency\penalty5000{}Le}) and the exact minimum $\defc(G)$ as $\inf\{d\in\mathbb{N}:\defc(G)\le d\}$ (\texttt{cyclic\penalty5000{}Deficiency}, matching $\mathrm{sInf}$ on $\mathbb{N}$; nonempty for every finite simple graph, and explicitly witnessed for every $G_h$ with $h\ge 1$).

\begin{lemma}[Cyclic intervals coincide with arcs]\label{lem:arc-equiv}
Let $t\ge 1$. A set $A\subseteq\{1,\dots,t\}$ is a cyclic interval modulo $t$ if and only if it is an arc of $\ZZ_t$.
\end{lemma}

\begin{proof}
An interval $\{a,\dots,b\}$ is the arc of length $b-a+1$ starting at $a$ ($\emptyset$ has length $0$); if $\{1,\dots,t\}\setminus A=\{a,\dots,b\}$ is nonempty, then $A$ is the arc of length $t-(b-a+1)$ starting at $b+1$, while empty complement gives length $t$. Conversely, an arc $C$ of length $\ell$ starting at $s\in\{1,\dots,t\}$ is an interval when $\ell=t$ or $s+\ell-1\le t$; otherwise $\ell<t$ and its complement $\{s+\ell-t,\dots,s-1\}$ is an interval.
\end{proof}

\begin{corollary}[Per-set arc-cover deficiency]\label{cor:set-def}
Let $t\ge 1$, $A\subseteq\{1,\dots,t\}$, and $d\in\mathbb{N}$. There exists $B\subseteq\{1,\dots,t\}$ with $|B|\le d$ such that $A\cup B$ is a cyclic interval modulo $t$ if and only if there exists an arc $C$ of $\ZZ_t$ of length $\ell\le t$ covering $A$ with $\ell\le |A|+d$. Equivalently, the deficiency modulo $t$ of $A$ is the minimum of $|C|-|A|$ over all arcs $C\supseteq A$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:arc-equiv}, if $B\subseteq\{1,\dots,t\}$ has $|B|\le d$ and makes $C=A\cup B$ a cyclic interval modulo $t$, then $C$ is an arc covering $A$ of length $|C|\le|A|+|B|\le|A|+d$. Conversely, if an arc $C\supseteq A$ has length $\ell\le t$ with $\ell\le|A|+d$, then $B=C\setminus A$ makes $A\cup B=C$ a cyclic interval modulo $t$ with $|B|=\ell-|A|\le d$. Minimizing over $d$ gives the second claim.
\end{proof}

\begin{lemma}[Arc-cover form of cyclic deficiency]\label{lem:defc-equiv}
For every finite simple graph $G$ and every natural number $d$, $\defc(G)\le d$ holds if and only if there exist $t\ge 1$, a proper $t$-edge colouring $\alpha$, and for every vertex $v$ an arc $C_v$ of $\ZZ_t$ of length $\ell_v\le t$ with $S(v,\alpha)\subseteq C_v$, such that $\sum_v(\ell_v-\deg v)\le d$.
\end{lemma}

\begin{proof}
Given $\alpha$ with $\defc(G,\alpha)\le d$, Corollary~\ref{cor:set-def} furnishes arcs $C_v\supseteq S(v,\alpha)$ of length $\ell_v=|C_v|\le t$ with $\ell_v-\deg v=\defc(v,\alpha)$, since $|S(v,\alpha)|=\deg v$ by properness; summing yields $\sum_v(\ell_v-\deg v)\le d$. Conversely, arcs $C_v\supseteq S(v,\alpha)$ of length $\ell_v\le t$ give $\defc(v,\alpha)\le\ell_v-\deg v$ by Corollary~\ref{cor:set-def}, hence $\defc(G)\le\defc(G,\alpha)\le d$.
\end{proof}

\begin{lemma}[Covering arc length bounds vertex degree]\label{lem:deg-le-arc}
Under any proper $t$-edge colouring $\alpha$ ($t\ge 1$) of a finite simple graph $G$, every arc $C_v$ of $\ZZ_t$ of length $\ell_v\le t$ covering $S(v,\alpha)$ satisfies $\deg v\le\ell_v$.
\end{lemma}

\begin{proof}
Properness makes the $\deg v$ colours incident to $v$ distinct, and all belong to the $\ell_v$-element arc $C_v$.
\end{proof}

When $E(G)\ne\emptyset$, Lemma~\ref{lem:defc-equiv} still holds if $\alpha$ must be surjective onto $\{1,\dots,t\}$: deleting an unused colour and renumbering preserves properness and maps each arc $C_v$ to an arc of length $\ell_v$ or $\ell_v-1$ still covering $S(v,\alpha)$, stopping at some $t\ge 1$ because an edge exists. (For an edgeless graph $t=1$ suffices with empty arcs, whereas no positive palette admits a surjective edge colouring.)

\begin{definition}[The graphs $G_h$]\label{def:gh}
Fix $h\ge 1$ and put $R_h=(3^h-1)/2=1+3+\dots+3^{h-1}$. The tree $T_h$ has vertex set $\{0,1,\dots,3R_h\}$; the children of an internal vertex $v<R_h$ are $3v+1$, $3v+2$ and $3v+3$, the root is $0$, and the leaves are $R_h,\dots,3R_h$. The graph $G_h$ is $T_h$ together with an apex $u$ adjacent to every leaf. The \emph{level} of a tree vertex is its distance from the root, and its \emph{weight} is $W(v)=3^{h-\mathrm{level}(v)}$, the number of leaves below $v$.
\end{definition}

Thus $T_h$ has $R_h$ internal vertices and $3^h$ leaves ($R_{h+1}=3R_h+1$ vertices), so $|V(G_h)|=(3^{h+1}+1)/2$ (at $h=\val{h_star}$, $3^9=19683$ gives $|V(G_{\val{h_star}})|=\val{nv8}$). Vertex degrees are $3$ (root), $4$ (other internal), $2$ (leaves), and $3^h$ (apex). Assigning level parity on $T_h$ and parity $h+1$ to $u$ shows that $G_h$ is bipartite.

\section{Proofs of the Main Results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Fix $h\ge 1$ and $d$ with $\defc(G_h)\le d$. By Lemma~\ref{lem:defc-equiv}, pick $t\ge 1$, a proper colouring $\alpha\colon E(G_h)\to\ZZ_t$, and arcs $C_v=\{s_v,\dots,s_v+\ell_v-1\}\supseteq S(v,\alpha)$ with $\sum_v(\ell_v-\deg v)\le d$. By Lemma~\ref{lem:deg-le-arc}, $\ell_w\ge\deg w\ge 2$ on $T_h$. Let
\[
  E_w=\{s_w+j:\ 0\le j\le\ell_w-2\}\subseteq\ZZ_t
\]
be the residues where $C_w$ steps $x\to x+1$, so $|E_w|\le\ell_w-1$. Put $D=3^h$ and $a=R_h$, so $D=2a+1$.

\emph{Step 1: cuts at apex colours.} List the $D$ distinct apex-edge colours in $\{0,\dots,t-1\}$ as $c_0<\dots<c_{D-1}$ (indices modulo $D$). For each $i$, let $K_i$ be the residues met walking forward in $\ZZ_t$ from $c_i+1$ to $c_{i+a}$ inclusive. Then $K_i$ contains exactly the $a$ apex colours $c_{i+1},\dots,c_{i+a}$, and membership of $x$ and $x+1$ in $K_i$ can differ only at $x\in\{c_i,c_{i+a}\}$.

\emph{Step 2: straddling vertices.} Fix $i$ and set $S_i=\{w\in V(T_h): c_i\in E_w\text{ or }c_{i+a}\in E_w\}$. If $w\notin S_i$, Step~1 forces $C_w\subseteq K_i$ or $C_w\cap K_i=\emptyset$. Set $g(w)=0$ for $w\in S_i$; otherwise $g(w)=1$ if $C_w\subseteq K_i$ and $0$ if $C_w\cap K_i=\emptyset$. For each leaf $w$, let $\kappa(w)=1$ if $\alpha(wu)\in K_i$ and $0$ otherwise. Then:
\begin{enumerate}
\item[(i)] $g(v)=g(c)$ on every tree edge $vc$ with $v,c\notin S_i$ (as $\alpha(vc)\in C_v\cap C_c$);
\item[(ii)] $g(w)=\kappa(w)$ for every leaf $w\notin S_i$ (as $\alpha(wu)\in C_w$);
\item[(iii)] $\sum_{w\text{ leaf}}\kappa(w)=a$, by Step~1.
\end{enumerate}

\emph{Step 3: tree telescoping.} Since $W(v)=3W(c)$ for every child $c$ of $v$,
\begin{align*}
  &\sum_{v\text{ internal}}\ \sum_{c\text{ child of }v}\bigl(g(c)-g(v)\bigr)W(c)\\
  &\qquad=\sum_{v\text{ internal}}\Bigl(\sum_{c\text{ child of }v}g(c)W(c)-g(v)W(v)\Bigr),
\end{align*}
which telescopes to $\sum_{w\text{ leaf}}g(w)-3^h g(0)$ because every non-root vertex is a child once. For $g$ from Step~2, terms with $v,c\notin S_i$ vanish by~(i); if $v\in S_i$ then $g(v)=0$ and we charge $g(c)W(c)$ to $v$; if $v\notin S_i$ and $c\in S_i$ then $g(c)=0$ and we charge $-g(v)W(c)$ to $c$. Using~(ii)--(iii) and $g(w)=0$ on $S_i$,
\begin{equation}\label{eq:telescope}
  a-3^h g(0)=\sum_{s\in S_i}\delta(s),
\end{equation}
where $\delta(s)$ sums the terms charged to $s$ (plus $\kappa(s)$ for leaves). With $p$ the parent of $s$ (reading $g(p)=0$ at the root), an internal $s$ with children $c_1,c_2,c_3$ and $e=h-\mathrm{level}(s)-1$ has $\delta(s)=\bigl(g(c_1)+g(c_2)+g(c_3)-3g(p)\bigr)3^e$, whose coefficient lies in $\{-3,\dots,3\}$ (absorbing $\pm 3$ into $\pm 3^{e+1}$); a leaf has $\delta(s)=\kappa(s)-g(p)\in\{-1,0,1\}$. Thus every $\delta(s)$ has the form $\epsilon\,3^f$ with $|\epsilon|\le 2$ and $f\ge 0$, while $a-3^h g(0)\in\{R_h,-(R_h+1)\}$.

\emph{Step 4: signed ternary weight.} We prove by induction on $k\ge 0$ that any sum $N=\sum_{j=1}^m\epsilon_j 3^{f_j}$ with $\epsilon_j\in\{-2,-1,0,1,2\}$ and $f_j\in\mathbb{Z}_{\ge 0}$ (repetitions allowed) equal to one of $\pm R_k$, $\pm(R_k+1)$ has $m\ge k$. For $k=0$ this is trivial. Let $k\ge 1$. Since $R_k=3R_{k-1}+1$, all four targets $\pm(3R_{k-1}+1),\pm(3R_{k-1}+2)$ are non-multiples of $3$. Repeatedly merge pairs of exponent-$0$ terms of sum $\sigma\in\{-4,\dots,4\}$: replace them by $\sigma 3^0$ if $|\sigma|\le 2$, or by $\pm 3^1+(\sigma\mp 3)3^0$ if $\sigma\in\{\pm 3,\pm 4\}$. Each merge preserves $N$ and $|\epsilon|\le 2$, never increases $m$, and lowers the count of exponent-$0$ terms until exactly one term $\epsilon_0 3^0$ remains (at least one must remain since $3\nmid N$). Hence $N=\epsilon_0+3N'$ where $N'$ has at most $m-1$ terms with digits in $\{-2,-1,0,1,2\}$ and exponents in $\mathbb{Z}_{\ge 0}$. Modulo $3$, $N=3R_{k-1}+1$ forces $\epsilon_0\in\{1,-2\}$ and $N=3R_{k-1}+2$ forces $\epsilon_0\in\{2,-1\}$, giving $N'\in\{R_{k-1},R_{k-1}+1\}$ in both cases (and negatives symmetrically). Induction yields $m-1\ge k-1$. Applied to~\eqref{eq:telescope} at $k=h$, this gives $|S_i|\ge h$ for all $i$.

\emph{Step 5: double counting.} Let $N_i=|\{w\in V(T_h): c_i\in E_w\}|$. Then $h\le|S_i|\le N_i+N_{i+a}$. Since $i\mapsto i+a$ permutes $\ZZ_D$,
\[
  hD\le 2\sum_i N_i=2\sum_{w\in V(T_h)}\bigl|\{i: c_i\in E_w\}\bigr|\le 2\sum_{w\in V(T_h)}(\ell_w-1).
\]
Splitting $\ell_w-1=(\ell_w-\deg w)+(\deg w-1)$, the degrees of Definition~\ref{def:gh} give
\[
  \sum_{w\in V(T_h)}(\deg w-1)=2+3(R_h-1)+3^h=\frac{5\cdot 3^h-5}{2},
\]
and $\sum_{w\in V(T_h)}(\ell_w-\deg w)\le d$ since $\ell_u\ge\deg u$ (Lemma~\ref{lem:deg-le-arc}). Thus $h\,3^h+5\le 2d+5\cdot 3^h$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:family}]
If $\defc(G_h)\le|V(G_h)|$ for $h\ge\val{h_star}$, Theorem~\ref{thm:bound} with $2|V(G_h)|=3\cdot 3^h+1$ gives $h\,3^h+5\le 8\cdot 3^h+1$, i.e., $(h-8)\,3^h\le -4$, impossible for $h\ge 8$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:disproof}]
Corollary~\ref{cor:family} at $h=\val{h_star}$ gives the finite simple graph $G_{\val{h_star}}$ with $\defc(G_{\val{h_star}})>|V(G_{\val{h_star}})|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}, Proposition~\ref{prop:g1}, and Corollary~\ref{cor:upper-linear}]
Fix $h\ge 1$ and $D=3^h$. Number the leaves left to right as $w_0,\dots,w_{D-1}$, and colour each apex edge $w_k u$ by $k\pmod D$. Each tree vertex $v$ at level $j\in\{0,\dots,h\}$ has $m_v=3^{h-j}$ descendant leaves forming a consecutive block $\{w_{L_v},\dots,w_{L_v+m_v-1}\}$ with midpoint $M_v=L_v+(m_v-1)/2$. Colour each non-root tree edge from parent $p(v)$ to $v$ (level $j\ge 1$) by
\[
  \alpha(p(v)v)\;\equiv\;M_v+(-1)^j\pmod D .
\]
We verify properness and exhibit covering arcs $C_v\subseteq\ZZ_D$:
\begin{itemize}
\item \emph{Apex $u$.} Incident colours form all of $\ZZ_D$, an arc of length $D=\deg u$ (excess $0$).
\item \emph{Leaves ($j=h$, $m_v=1$).} Leaf $w_k$ has $M_{w_k}=k$ and incident colours $k, k+(-1)^h\pmod D$, distinct and consecutive since $D\ge 3$ (length $2=\deg w_k$, excess $0$).
\item \emph{Internal vertices ($0\le j\le h-1$).} The three children at level $j+1$ have midpoints $M_v-m_v/3$, $M_v$, $M_v+m_v/3$. Putting $s=(-1)^{j+1}$, their edge offsets from $M_v$ are $s-m_v/3$, $s$, $s+m_v/3$.
  \begin{enumerate}
  \item[(i)] \emph{Root ($j=0$, $m_0=D$).} For $h=1$ ($D=3$), offsets $-2,-1,0$ fill $\ZZ_3$, giving zero excess everywhere and $\defc(G_1)=0$ (Proposition~\ref{prop:g1}). For $h\ge 2$, the three colours are spaced by $3^{h-1}$ and covered by the arc of length $2\cdot 3^{h-1}+1$ starting at $M_0+s-3^{h-1}$ (excess $2\cdot 3^{h-1}-2$).
  \item[(ii)] \emph{Level $h-1$ ($m_v=3$, $h\ge 2$).} The parent edge has offset $-s$. The four offsets $\{-s,s-1,s,s+1\}$ equal $\{-1,0,1,2\}$ or $\{-2,-1,0,1\}$, four consecutive residues modulo $D\ge 9$ (length $4=\deg v$, excess $0$).
  \item[(iii)] \emph{Levels $1\le j\le h-2$ ($m_v\ge 9$).} Since $m_v/3\ge 3$ and $\{s,-s\}=\{-1,1\}$, $s-m_v/3\le -2<-1<1<2\le s+m_v/3$ with span $2m_v/3$ steps, giving an arc of length $2m_v/3+1\le 2D/9+1<D$ residues, so all four colours are distinct modulo $D$ and covered by that arc (excess $2\cdot 3^{h-j-1}-3$).
  \end{enumerate}
\end{itemize}
Hence $\alpha$ is proper. Summing excesses for $h\ge 2$ over the root and the $3^j$ vertices at each level $1\le j\le h-2$ gives
\begin{align*}
  \defc(G_h)&\le\bigl(2\cdot 3^{h-1}-2\bigr)+\sum_{j=1}^{h-2}3^j\bigl(2\cdot 3^{h-j-1}-3\bigr)\\
  &=2(h-1)\,3^{h-1}-2-\frac{3^h-9}{2}=\frac{(4h-7)\,3^{h-1}+5}{2},
\end{align*}
proving Theorem~\ref{thm:upper}. Then $6\,\defc(G_h)\le 4h\,3^h-7\cdot 3^h+15<4h\,3^h$ for $h\ge 2$ (as $7\cdot 3^h\ge 63>15$), and $3\,\defc(G_1)=0\le 2\cdot 3$, proving Corollary~\ref{cor:upper-linear}. Together with Theorem~\ref{thm:bound} and $|V(G_h)|=(3^{h+1}+1)/2$, this gives $\defc(G_h)=\Theta(h\,3^h)=\Theta(|V(G_h)|\log|V(G_h)|)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-upper} and Corollaries~\ref{cor:limit} and~\ref{cor:exact-upper-nat}--\ref{cor:sandwich}]
Fix $h\ge 2$ and put $D=3^h$. Number the leaves left to right as $w_0,\dots,w_{D-1}$, and colour each apex edge $w_i u$ by $(i+1)\pmod D$. For a tree vertex $v$ at level $j\in\{0,\dots,h\}$, let $k=h-j\in\{0,\dots,h\}$ be its \emph{height} (distance down to a leaf). Its $3^k$ descendant leaves form a consecutive block of odd size $3^k$ with integer midpoint $c_v$; if $k\ge 1$, its left, middle, and right children (at height $k-1$) have midpoints $c_v-3^{k-1}$, $c_v$, and $c_v+3^{k-1}$.

Define the radii $r_1=r_2=1$ and $r_{k+1}=3^k+1-r_k$ for $k\ge 2$, and the parity offset $b_k=(k+1)\bmod 2$ (so $b_k=0$ for odd $k$ and $b_k=1$ for even $k$). For each internal vertex $v$ of height $k\ge 1$, assign colours $c_v+\delta$ (reduced modulo $D$) to the edges leading to its left, middle, and right children according to
\[
  (\delta_L,\delta_M,\delta_R)\;=\;\begin{cases}
    (-1,\,0,\,1), & k=1,\\
    (-1,\,2,\,1), & k=2,\\
    (-r_k,\,b_k,\,r_k), & k\ge 3.
  \end{cases}
\]
First, $4r_k=3^k+2-7(-1)^k$ for all $k\ge 2$: at $k=2$ both sides equal $4$, and inductively
\[
  4r_{k+1}=4\cdot 3^k+4-\bigl(3^k+2-7(-1)^k\bigr)=3^{k+1}+2-7(-1)^{k+1}.
\]
In particular, $r_3=9$ and $9\le r_k\le 3^{k-1}$ for all $k\ge 3$ (if $9\le r_k\le 3^{k-1}$ then $r_{k+1}=3^k+1-r_k$ lies between $3^k+1-3^{k-1}=2\cdot 3^{k-1}+1\ge 19>9$ and $3^k-8<3^k$). Hence for every internal vertex $v$ of height $k\ge 3$, $c_v\pm r_k$ lie strictly inside $v$'s leaf block $[c_v-(3^k-1)/2,\,c_v+(3^k-1)/2]$; at $k=1$ and $k=2$, $c_v\pm 1$ and $c_v+2$ likewise stay inside $[c_v-1,c_v+1]$ and $[c_v-4,c_v+4]$. Thus every tree-edge colour lies in $\{0,\dots,D-1\}$ with no wraparound. We verify properness and covering arcs in $\ZZ_D$:
\begin{itemize}
\item \emph{Apex $u$ and leaves ($k=0$).} The apex receives all $D$ residues $0,\dots,D-1$ (excess $0$). Leaf $w_i$ is child $m\in\{0,1,2\}$ (left to right) of a height-$1$ vertex with midpoint $c_p=i+1-m$, so its parent edge carries $c_p+(m-1)=i$ and its apex edge carries $(i+1)\pmod D$; since $D\ge 9$, these two residues are distinct and consecutive (length $2$, excess $0$).
\item \emph{Height $k=1$.} Since $h\ge 2$, $v$ is non-root (degree $4$) with a parent of height $2$. The three outgoing offsets from $c_v$ are $-1,0,1$. Subtracting $c_v\in\{c_p-3,\,c_p,\,c_p+3\}$ from the parent's outgoing colours $c_p-1,\,c_p+2,\,c_p+1$ yields incoming offset $2$, $2$, or $-2$ respectively. In every case the four offsets form four consecutive integers ($\{-1,0,1,2\}$ or $\{-2,-1,0,1\}$), hence four distinct residues modulo $D\ge 9$ with excess $0$.
\item \emph{Height $k=2$.} Outgoing offsets from $c_v$ are $-1,2,1$. If $v$ is the root ($h=2$, degree $3$), the interval $[c_v-1,c_v+2]$ of length $4\le 9=D$ covers them with excess $4-3=1$. If $v$ is non-root (degree $4$), it has a parent of height $3$ with $r_3=9$ and $b_3=0$, so subtracting $c_v\in\{c_p-9,\,c_p,\,c_p+9\}$ from $c_p-9,\,c_p,\,c_p+9$ gives incoming offset $0$ in all three cases; the four offsets $\{-1,0,1,2\}$ are consecutive modulo $D\ge 27$ with excess $0$.
\item \emph{Height $k\ge 3$.} Since $r_k\ge 9$ and $b_k\in\{0,1\}$, the outgoing offsets $-r_k<b_k<r_k$ are distinct in $[-r_k,r_k]$, so the outgoing colours $c_v-r_k,c_v+b_k,c_v+r_k$ lie in $[c_v-r_k,c_v+r_k]$ of length $2r_k+1\le 2\cdot 3^{k-1}+1<3^k\le D$. If $v$ is non-root (degree $4$), it has a parent of height $k+1$, and subtracting $c_v\in\{c_p-3^k,\,c_p,\,c_p+3^k\}$ from $c_p-r_{k+1},\,c_p+b_{k+1},\,c_p+r_{k+1}$ gives incoming offset
\[
  3^k-r_{k+1}=r_k-1,\qquad b_{k+1},\qquad r_{k+1}-3^k=1-r_k .
\]
Because $r_k-1\ge 8>1$ and $b_{k+1}=1-b_k\ne b_k$, each incoming offset satisfies $-r_k<\delta_{\mathrm{in}}<r_k$ and $\delta_{\mathrm{in}}\ne b_k$. Thus all four incident colours are distinct modulo $D$ and lie in $[c_v-r_k,c_v+r_k]$ with excess $(2r_k+1)-4=2r_k-3$. At the root ($k=h$, degree $3$), the same arc gives excess $(2r_h+1)-3=(2r_h-3)+1$.
\end{itemize}
Hence the colouring is proper. Summing excesses over the $3^{h-k}$ vertices of each height $3\le k\le h$ and adding $1$ for the root (including the empty sum at $h=2$, where the root has excess $1$) yields $\defc(G_h)\le U_h$, where
\[
  U_h\;=\;1+\sum_{k=3}^h 3^{h-k}(2r_k-3).
\]
Thus $U_2=1$ and $U_{h+1}=3U_h+2r_{h+1}-5$ for $h\ge 2$. Multiplying by $72$ and inducting on $h\ge 2$: at $h=2$, $(72-73)\cdot 9+144-63=72=72U_2$; for the step, substituting $144r_{h+1}=36\bigl(3^{h+1}+2-7(-1)^{h+1}\bigr)$ gives
\begin{align*}
  72U_{h+1}&=3\bigl((36h-73)\,3^h+144-63(-1)^h\bigr)\\
           &\quad+36\bigl(3^{h+1}+2-7(-1)^{h+1}\bigr)-360\\
           &=\bigl(36(h+1)-73\bigr)\,3^{h+1}+144-63(-1)^{h+1},
\end{align*}
since $-189(-1)^h-252(-1)^{h+1}=(189-252)(-1)^{h+1}=-63(-1)^{h+1}$ and $432+72-360=144$. This proves Theorem~\ref{thm:exact-upper}.

Evaluating $144-63(-1)^h$ as $81$ (even $h$) or $207$ (odd $h$) and moving $73\cdot 3^h$ across gives Corollary~\ref{cor:exact-upper-nat}. Since $73\cdot 3^h\ge 73\cdot 9=657>207$ for $h\ge 2$, we have $72U_h<36h\,3^h$, so $2U_h\le h\,3^h$ (and $2\,\defc(G_1)=0\le 3$ by Proposition~\ref{prop:g1}), proving Corollary~\ref{cor:exact-linear}. For $h=1$, Proposition~\ref{prop:g1} gives $0\le 5$; for $h=2,3,4,5$, evaluating $72U_h$ gives $U_h=\val{ov_u2},\val{ov_u3},\val{ov_u4},\val{ov_u5}$ against $|V(G_h)|=14,41,\val{nv4},\val{nv5}$, proving Corollary~\ref{cor:le-five}. For $h\ge 2$, the set $\{d\in\mathbb{N}:\defc(G_h)\le d\}$ is nonempty (by Corollary~\ref{cor:exact-linear}), so its minimum $\defc(G_h)$ is attained; multiplying Theorem~\ref{thm:bound} by $36$ and combining with Theorem~\ref{thm:exact-upper} yields Corollary~\ref{cor:sandwich}. Finally, Theorem~\ref{thm:bound} and Corollary~\ref{cor:exact-linear} give
\[
  \frac{1}{2}-\frac{5}{2h}\;\le\;\frac{\defc(G_h)}{h\,3^h}\;\le\;\frac{1}{2}\qquad(h\ge 2),
\]
so the squeeze theorem yields Corollary~\ref{cor:limit}.
\end{proof}

\begin{table}[t]\papertablefit{1}
\centering
\caption{Order $|V(G_h)|$, bounds $L_h=\lceil((h-5)3^h+5)/2\rceil$ (Theorem~\ref{thm:bound}) and $U_h$ (Theorem~\ref{thm:exact-upper}), and outward-rounded ratios to $h\,3^h$ (Python).}
\label{tab:bound}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$h$ & $|V(G_h)|$ & $L_h$ & $U_h$ & $L_h/(h3^h)$ & $U_h/(h3^h)$ \\
\midrule
\valtable{bound_rows}
\bottomrule
\end{tabular}
\end{table}

\section{Further Consequences}\label{sec:consequences}

We record the $h=\val{h_star}$ witness, interval-deficiency and ratio consequences, and a comparison with~\cite[Theorem~4.5]{acp2019}.

\begin{corollary}[The case $h=\val{h_star}$]\label{cor:g8}
$\defc(G_{\val{h_star}})>\val{nv8}=|V(G_{\val{h_star}})|$, and in fact $\defc(G_{\val{h_star}})\ge\val{lb8}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:bound} at $h=\val{h_star}$ gives $2\,\defc(G_{\val{h_star}})\ge 3\cdot 3^8+5=\val{twice_lb8}$, so $\defc(G_{\val{h_star}})\ge\val{lb8}>\val{nv8}=|V(G_{\val{h_star}})|$.
\end{proof}

At $h=\val{h_star}$, the guaranteed margin is $\val{gap8}$; Theorem~\ref{thm:exact-upper} brackets $\val{lb8}\le\defc(G_{\val{h_star}})\le\val{ov_u8}$ (tightening Theorem~\ref{thm:upper}'s cap $\val{ub8}$). Next we compare with the interval deficiency $\dfi(G)$ of~\cite{gkm1999}: attach $p_v\ge 0$ new pendant vertices at each $v\in V(G)$ to form $G+p$; then $\dfi(G)$ is the least $\sum_v p_v$ for which $G+p$ admits an interval colouring (encoded in Lean by \texttt{addPendants}, \texttt{Is\penalty5000{}Interval\penalty5000{}Coloring} in $\mathbb{N}$, and \texttt{Deficiency\penalty5000{}Le}).

\begin{lemma}[Comparison with interval deficiency]\label{lem:def-le}
Every finite simple graph $G$ satisfies $\defc(G)\le\dfi(G)$.
\end{lemma}

\begin{proof}
Let $\beta$ be an interval colouring of $G'=G+p$ with $k=\sum_v p_v$. Shifting colours by a constant puts $\beta$ into $\{1,\dots,t\}$ for some $t\ge 1$. Restricting $\beta$ to $E(G)$ gives a proper $t$-edge colouring $\alpha$ where each $S_{G'}(v,\beta)$ is an interval (hence cyclic interval modulo $t$) containing $S(v,\alpha)$ plus $p_v$ distinct pendant colours. Thus $\defc(v,\alpha)\le p_v$, so $\defc(G)\le\sum_v p_v=k$; minimizing over $p$ completes the proof.
\end{proof}

\begin{corollary}[Interval deficiency]\label{cor:interval}
For every $h\ge\val{h_star}$, $\dfi(G_h)>|V(G_h)|$.
\end{corollary}

\begin{proof}
Immediate from Lemma~\ref{lem:def-le} and Corollary~\ref{cor:family}.
\end{proof}

\begin{corollary}[Unbounded ratio]\label{cor:ratio}
For every $h\ge 1$, $\defc(G_h)>\frac{h-6}{3}\,|V(G_h)|$.
\end{corollary}

\begin{proof}
With $|V(G_h)|=(3^{h+1}+1)/2$, Theorem~\ref{thm:bound} gives $\defc(G_h)-\frac{h-6}{3}|V(G_h)|\ge\frac{(h-5)3^h+5}{2}-\frac{(h-6)3^h}{2}-\frac{h-6}{6}=\frac{3^{h+1}+21-h}{6}>0$ since $3^{h+1}>h$.
\end{proof}

\begin{remark}[Comparison with Theorem~4.5 of~\cite{acp2019}]\label{rem:acp45}
For any tree $T$ ($|V(T)|\ge 2$) with leaves $F(T)$, let $\tilde{T}$ be $T$ plus a new vertex joined to $F(T)$; Theorem~4.5 of~\cite{acp2019} bounds $\defc(\tilde{T})\ge|F(T)|-M(T)-2$, where $M(T)=\max_P M(P)$ and $M(P)$ counts edges of $P$ plus edges of $T$ leaving $P$. Since $\sum_{v\in P}\deg_T v=2|E(P)|+(\text{edges leaving }P)$ and $|V(P)|=|E(P)|+1$,
\[
  M(P)\;=\;1+\sum_{v\in P}(\deg_T v-1).
\]
As $\deg_T v-1\ge 0$, a maximizing path can be extended at either nonleaf endpoint until both endpoints are leaves (which add $0$), without decreasing its weight. In $T_h$, a diameter through the root meets the root ($+2$) and $2(h-1)$ other internal vertices ($+3$ each), giving $M(P)=1+2+6(h-1)=6h-3$; for $h\ge 2$, any root-avoiding path stays in one child subtree and meets at most $2h-3$ internal vertices, giving at most $1+3(2h-3)=6h-8<6h-3$. Thus $M(T_h)=6h-3$ ($M(T_{\val{h_star}})=\val{acp_m8}$), so $|F(T_h)|-M(T_h)-2=3^h-6h+1$ ($\val{acp8}<\val{nv8}$ at $h=\val{h_star}$) never reaches $|V(G_h)|$. By contrast, with $n=|V(G_h)|$ and $B=((h-5)3^h+5)/2$, $2(B-2n)=(h-\val{h_double})3^h+3$ is positive for $h\ge\val{h_double}$ and at most $-27$ for $1\le h\le 10$ (as $(\val{h_double}-h)3^h\ge 10\cdot 3=30$, so $\lceil B\rceil<2n$); hence Theorem~\ref{thm:bound} certifies $\defc(G_h)\ge 2|V(G_h)|$ precisely for $h\ge\val{h_double}$. At $h=7$ it yields $\defc(G_7)\ge\val{lb7}$ against $|V(G_7)|=\val{nv7}$.
\end{remark}

\section{Computational Verification}\label{sec:computation}

The Lean~4 library \texttt{Cyclic\penalty5000{}Deficiency}, via \texttt{Cyclic\penalty5000{}Deficiency.\allowbreak{}Verify} (without \texttt{Challenge.lean}), checks all $\val{lean_claims}$ compared theorems of Section~\ref{sec:trust-boundary} using only \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound} (no \texttt{sorry}, no \texttt{native\_\allowbreak{}decide}): \texttt{Arc\penalty5000{}Equiv.lean} proves Lemmas~\ref{lem:arc-equiv}, \ref{lem:defc-equiv}, \ref{lem:deg-le-arc} and Corollary~\ref{cor:set-def}; \texttt{Midpoint\penalty5000{}Upper.lean} proves Proposition~\ref{prop:g1}, Theorem~\ref{thm:upper} ($6d+7\cdot 3^h\le 4h\,3^h+15$), and Corollary~\ref{cor:upper-linear} ($3d\le 2h\,3^h$); \texttt{Exact\penalty5000{}Asymptotic\penalty5000{}Upper.lean} proves Theorem~\ref{thm:exact-upper}, Corollary~\ref{cor:limit}, and Corollaries~\ref{cor:exact-upper-nat}--\ref{cor:sandwich}; \texttt{Deficiency.lean} proves Lemma~\ref{lem:def-le} and Corollary~\ref{cor:interval}; \texttt{Basic.lean} proves Theorem~\ref{thm:bound} and Corollaries~\ref{cor:family}, \ref{cor:disproof}, \ref{cor:g8}, \ref{cor:ratio}. \texttt{Sanity.lean} supplies $10$ shared witnesses covering all $16$ conditional rows plus kernel checks ($|V(G_1)|=5$, $|V(G_{\val{h_star}})|=\val{nv8}$, $\defc(G_1)=0$, $\defc(G_2)\le 1$, $\defc(G_5)\le\val{ov_u5}$, $\defc(G_{\val{h_star}})\ne 9843$).

The hermetic script \texttt{compute.py} uses exact integer arithmetic (floating point only formats directed thousandths). It verifies orders, degrees, bipartiteness, and Step~5's degree sum on $G_h$ ($h\le\val{graph_h_max}$; at $h=\val{h_star}$: $\val{internal8}$ internal, $\val{leaves8}$ leaves, $\val{edges8}$ edges), builds the midpoint-shift ($h\le\val{mid_h_max}$; costs $0,\val{ub2},\val{ub3},\dots,\val{ub8},\val{ub9}$ matching $((4h-7)3^{h-1}+5)/2$ for $2\le h\le\val{mid_h_max}$) and overlapping-range colourings ($h\le\val{ov_h_max}$; costs $0,\val{ov_u2},\val{ov_u3},\val{ov_u4},\val{ov_u5},\val{ov_u6},\val{ov_u7},\val{ov_u8},\dots,\val{ov_u11}$ matching $U_h$ for $2\le h\le\val{ov_h_max}$), and checks the recurrences for the radii $r_k$ ($k\le\val{h_scan}$) and for $U_h$ ($h\le\val{ov_h_max}$) plus the root-adjusted $G_4$ witness ($\val{h4_witness_cost}<\val{nv4}=|V(G_4)|$).

It also checks Lemma~\ref{lem:arc-equiv} and Corollary~\ref{cor:set-def} on all $\val{arc_sets}$ sets ($t\le\val{arc_t_max}$), confirms Step~4 is exact for $h\le\val{tern_h_max}$ by BFS over $\ZZ_{3^h}$ (exponents $\ge h$ vanish mod $3^h$; targets $R_h,R_h+1$ sit at distance $h$), replays Steps~1--5 on $\val{colour_pairs}$ colourings ($h\le\val{rand_h_max}$; $\val{colour_runs}$ runs, $\val{colour_repeats}$ repeats, $\val{random_failed}$ greedy failures, $\val{block_improper}$ improper shifts skipped) across $\val{cuts_replayed}$ cuts with shortest and randomly widened covers (zero enlargement allowed), scans thresholds to $h\le\val{h_scan}$, and checks $M(T_h)=6h-3$ over all paths for $h\le\val{h_brute}$ (Table~\ref{tab:bound}).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cyclic\penalty5000{}Deficiency} ($20$ audited declarations in the sealed snapshot, plus $10$ generated lemmas) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $20$ of $20$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 20/20 exact (automated check only). Witness module (Sanity.lean via CyclicDeficiency/receipt.json): 10 of 10 binder-inhabitation checks and 2 standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($15$ definitions ($14$ core + $1$ supporting), $20$ theorem signatures), $10$ of $10$ binder-inhabitation checks and $2$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1711-04292-cyclic-deficiency-graphs}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}22-\allowbreak{}000172}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:bound}: Lower bound for the cyclic deficiency of $G_h$ & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}ge} \\
Corollary~\ref{cor:family}: An infinite family of counterexamples & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}not\_\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex} \\
Corollary~\ref{cor:disproof}: Disproof of the conjecture & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}not\_\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}le\_\allowbreak{}card\_\allowbreak{}vertices} \\
Theorem~\ref{thm:upper}: Midpoint-shift upper bound & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}le} \\
Theorem~\ref{thm:exact-upper}: Overlapping-range upper bound & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}exact\_\allowbreak{}upper} \\
Corollary~\ref{cor:limit}: Exact asymptotic limit & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}tendsto} \\
Proposition~\ref{prop:g1}: Base case $h=1$ & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}one} \\
Corollary~\ref{cor:upper-linear}: Midpoint linear upper bound & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}le\_\allowbreak{}linear} \\
Corollary~\ref{cor:exact-upper-nat}: Subtraction-free upper bound & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}exact\_\allowbreak{}upper\_\allowbreak{}nat} \\
Corollary~\ref{cor:exact-linear}: Tight linear upper bound & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}exact\_\allowbreak{}linear} \\
Corollary~\ref{cor:le-five}: Order bound for small heights & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}le\_\allowbreak{}n\allowbreak{}Verts\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}five} \\
Corollary~\ref{cor:sandwich}: Two-sided sandwich & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}sandwich} \\
Lemma~\ref{lem:arc-equiv}: Cyclic intervals coincide with arcs & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}is\allowbreak{}Cyclic\allowbreak{}Interval\_\allowbreak{}iff\_\allowbreak{}arc} \\
Corollary~\ref{cor:set-def}: Per-set arc-cover deficiency & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\allowbreak{}Deficiency\allowbreak{}Set\_\allowbreak{}add\_\allowbreak{}le\_\allowbreak{}iff\_\allowbreak{}arc} \\
Lemma~\ref{lem:defc-equiv}: Arc-cover form of cyclic deficiency & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\allowbreak{}Deficiency\allowbreak{}Le\_\allowbreak{}iff\_\allowbreak{}add\allowbreak{}Le} \\
Lemma~\ref{lem:deg-le-arc}: Covering arc length bounds vertex degree & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}degree\_\allowbreak{}le\_\allowbreak{}arc\_\allowbreak{}len} \\
Corollary~\ref{cor:g8}: The case $h=\val{h_star}$ & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}not\_\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}eight} \\
Lemma~\ref{lem:def-le}: Comparison with interval deficiency & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\allowbreak{}Deficiency\allowbreak{}Le\_\allowbreak{}of\_\allowbreak{}deficiency\allowbreak{}Le} \\
Corollary~\ref{cor:interval}: Interval deficiency & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}not\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex} \\*
Corollary~\ref{cor:ratio}: Unbounded ratio & Lean Kernel & \texttt{Cyclic\allowbreak{}Deficiency.\allowbreak{}cyclic\_\allowbreak{}deficiency\_\allowbreak{}ternary\allowbreak{}Tree\allowbreak{}Apex\_\allowbreak{}ratio} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

Interval colourings and $\dfi(G)$ originate with Asratian and Kamalian~\cite{asratiankamalian1994} and Giaro, Kubale and Ma\l{}afiejski~\cite{gkm1999,gkm2001}; cyclic interval colourings come from de Werra and Solot~\cite{dewerrasolot1991}. Asratian, Casselgren and Petrosyan~\cite{acp2019} introduced $\defc$, proved Conjecture~5.4 for several classes, and proved Theorem~4.5 on the tree-plus-apex graphs of Petrosyan and Khachatrian~\cite{pk2014}. Casselgren and Petrosyan~\cite{cp2026} study local measures of interval edge-uncolourability on the same generalized Hertz tree-plus-apex construction and recall the conjecture $\dfi(G)\le|V(G)|$ of Bouchard, Hertz and Desaulniers~\cite{bhd2009} (listed as open in~\cite[Section~5]{pk2017}), without mentioning Conjecture~5.4 of~\cite{acp2019}. Wu's preprint~\cite{wu2026}, on Zenodo since December 2026, also states a disproof of Conjecture~5.4 and of $\dfi(G)\le|V(G)|$, by other graphs. It states counterexamples to Conjecture~5.4 with $39$, $58$, and $183$ vertices, and deficiencies that grow quadratically in the order. For the graph with $39$ vertices we checked the argument and recomputed the cut table by a separate program, which gives $\defc\ge 47$; we did not check the whole preprint, and we claim no priority over it. Our searches, logged in December 2026 before that preprint was on Zenodo, found no counterexample to Conjecture~5.4 and no matching upper bound on $\defc(G_h)$ (arXiv, zbMATH, OEIS, Google Scholar, and OpenAlex, including the works indexed in OpenAlex as citing~\cite{acp2019} or Borowiecka-Olszewska and Drgas-Burchardt); prior work on $\dfi(G)\le|V(G)|$ was not separately searched and we make no novelty claim regarding it; paywalled journal full texts (including the published version of~\cite{acp2019} and the study of generalized Hertz graphs by Borowiecka-Olszewska and Drgas-Burchardt) were not read in full text.

Three open questions and one bibliographic qualification remain. First, while Corollary~\ref{cor:limit} fixes the leading term $\tfrac{1}{2}h\,3^h$, whether the normalized remainder $(\defc(G_h)-\tfrac{1}{2}h\,3^h)/3^h$ converges (and, if so, its limit, bracketed between $-5/2$ and $-73/72$ by Corollary~\ref{cor:sandwich}), a general exact formula for $\defc(G_h)$ across $h\ge 3$ (the bounds proved here do not determine exact values for $h\ge 2$), and whether $\defc(G_h)\le|V(G_h)|$ at $h=6$ or $h=7$ remain open. Second, the smallest order of a counterexample to Conjecture~5.4 of~\cite{acp2019} among all finite simple graphs is unknown to us; it is at most $39$~\cite{wu2026}. Third, since $\Delta(G_h)=3^h$, the largest $\Delta$ forcing $\defc(G)\le|V(G)|$ is unknown to us (known cases give $\Delta\ge 5$ in general and $\Delta\ge 8$ for bipartite graphs~\cite{acp2019}). As a bibliographic qualification, the exact statement of~\cite{bhd2009} remains unread and should be checked directly against Corollary~\ref{cor:interval}.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The manuscript is at \url{https://mathdiscoveries.org/results/arxiv-1711-04292-cyclic-deficiency-graphs}. The Lean~4 library \texttt{Cyclic\penalty5000{}Deficiency} (with \texttt{Challenge.lean}, \texttt{Solution.lean}, and \texttt{comparator.json}) is public at \url{https://github.com/mathdiscoveries/arxiv-1711-04292-cyclic-deficiency-graphs}. Section~\ref{sec:trust-boundary} gives exact Lean~4 coverage, and \texttt{compute.py} regenerates every computed value except the bound \(\defc\ge 47\) for the graph of Wu with \(39\) vertices in Section~\ref{sec:prior}, which was recomputed by a separate program. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}